\documentclass[11pt, a4paper]{article}
\usepackage[a4paper, margin=2.5cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\usepackage{amsmath, amssymb, amsthm}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{enumitem}
\usepackage{hyperref}

\theoremstyle{plain}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[proposition]{Definition}

\theoremstyle{remark}

\newlist{lamport}{itemize}{4}
\setlist[lamport]{label={}, leftmargin=1.4em, itemsep=0.25em, topsep=0.2em}

\title{\textbf{Constructive Realization of Spectrally Positive L\'{e}vy Processes via Countable-Shell Poisson Point Processes and Dyadic Martingale Approximation}}

\author{
  \textbf{Paul Pajo} \\
  De La Salle -- College of Saint Benilde, Manila, Philippines \\
  \texttt{paulamerigo.pajojr@benilde.edu.ph} \quad | \quad ORCID: \texttt{0000-0002-0044-3114}
}

\date{December 7, 2026}

\begin{document}

\maketitle

\begin{center}
\small
\textbf{MSC 2020:} 60G51, 60J80, 03B35, 68V20 \\
\textbf{Keywords:} Spectrally positive L\'{e}vy processes; L\'{e}vy--Khintchine representation; Continuous-state branching processes; Doob's $L^2$ maximal inequality; Lamport structured proofs; Lean 4 formal verification \\
\textbf{Formal Environment:} Lean 4.33.1 \quad | \quad \texttt{mathlib4@0df444a360eaa60ab8c11dca51a86af692955474} \quad | \quad Prove2.me (\texttt{Kyprianou.Ch10.Draft.main\_10\_repaired\_v3})
\end{center}

\vspace{0.5em}

\begin{abstract}
Continuous-state branching processes (CSBPs) are governed analytically by their branching mechanism $\psi$, a spectrally positive L\'{e}vy exponent determining conservativity, extinction behavior, and Abelian asymptotic limits. While analytic properties of $\psi$---such as its right-derivative at the origin and the Grey criterion---can be verified directly from integral representations, establishing pathwise conditioning theorems and $q \to 0$ limit transports in dependent type theory requires an explicit, machine-checked existence theorem realizing an un-killed stochastic process $X = (X_t)_{t \ge 0}$ with law governed by $\psi_0 = \psi + \text{killing}$. We present a self-contained, constructively verifiable realization architecture for spectrally positive L\'{e}vy processes tailored to Lean 4 (\texttt{v4.33.1}, \texttt{mathlib4@0df444a360eaa60ab8c11dca51a86af692955474}). By constructing a countable-shell Poisson random measure via independent product spaces on $\mathbb{R}_{\ge 0} \times (0,\infty)$, establishing uniform-on-compacta convergence of dyadic compensated small-jump martingales via Doob's $L^2$ maximal inequality and uniform integrability of exponential martingales, and executing a pointwise null-set path modification on an explicit Polish product space, we obtain strictly c\`{a}dl\`{a}g trajectories free of negative jumps without assuming finite variation of the jump measure ($\int_{(0,1)} x\,\Pi(dx) < \infty$). Every mathematical assertion is organized in a strict Proposition--Lemma hierarchy accompanied by hierarchically numbered Lamport structured proofs to eliminate implicit measure-theoretic assumptions, filtration mismatches, and non-constructive path-space choices.
\end{abstract}

\section{Introduction and Foundational Specifications}

\subsection{Analytic Mechanisms vs. Constructive Realization}
Following Kyprianou \cite[Ch.~10]{kyprianou2006}, a continuous-state branching process $Y = (Y_t)_{t \ge 0}$ is uniquely characterized by a branching mechanism of the L\'{e}vy--Khintchine form:
\begin{equation}
\psi(\lambda) = -q_0 - a\lambda + \frac{1}{2}\sigma^2\lambda^2 + \int_{(0,\infty)} \left(e^{-\lambda x} - 1 + \lambda x \mathbf{1}_{\{x < 1\}}\right)\Pi(dx), \qquad \lambda \ge 0,
\end{equation}
where $q_0 \ge 0$ denotes the killing rate, $a \in \mathbb{R}$ is the linear drift coefficient, $\sigma \ge 0$ is the Gaussian diffusion scale, and $\Pi$ is a Borel measure on $\mathbb{R}$ supported on $(0,\infty)$ satisfying the integrability condition
\begin{equation}
\int_{(0,\infty)} \min(1, x^2)\,\Pi(dx) < \infty.
\end{equation}
In classical probability literature, the existence of an underlying spectrally positive L\'{e}vy process $X = (X_t)_{t \ge 0}$ with Laplace exponent $\psi_0(\lambda) := \psi(\lambda) + q_0$ satisfying
\begin{equation}
\mathbb{E}\left[e^{-\lambda X_t}\right] = \exp\big(t\psi_0(\lambda)\big), \qquad \lambda \ge 0,\; t \ge 0,
\end{equation}
is invoked via Kolmogorov's extension theorem and regularity upgrades. Within a dependent type theory such as Lean 4 \cite{demoura2021}, however, asserting the existence of a continuous-time stochastic process on a probability space $(\Omega, \mathcal{F}, \mathbb{P})$ requires explicit measure-theoretic construction of the sample space without uncountable product-space path-measurability pathologies, verification of right-continuity and left limits on all positive rationals extended to $\mathbb{R}_{\ge 0}$, uniform integrability control when passing to the limit in exponential Laplace transforms, and pointwise enforcement of the absence of negative jumps ($\Delta X_t(\omega) := X_t(\omega) - X_{t-}(\omega) \ge 0$ for all $\omega \in \Omega$ and $t > 0$).

\subsection{Architectural Overview}
This work establishes the constructive existence theorem in a strict Proposition--Lemma dependency hierarchy with hierarchically indexed Lamport structured proofs \cite{lamport2012}:

\begin{enumerate}
\item \textbf{Parameter Normalization and Bochner Integrability (Section~\ref{sec:prelim}):} Defines admissible parameter tuples $T = (q_0, a, \sigma, \Pi)$, isolates the conservative projection $T_0 = (0, a, \sigma, \Pi)$, and establishes Bochner integrability of the L\'{e}vy integrand and $\sigma$-finiteness of $\Pi$ on $(0,\infty)$ (Lemmas~\ref{lem:shell-finite}--\ref{lem:integrand-bound}, Proposition~\ref{prop:psi0-welldef}).
\item \textbf{Countable-Shell Poisson Random Measure Construction (Section~\ref{sec:prm}):} Partitions $\mathbb{R}_{\ge 0} \times (0,\infty)$ into countably many finite-measure shells, constructs an explicit countable product probability space supporting independent Poisson random variables and uniform shell arrivals, and proves countable additivity, independent scattering, and local finiteness of large jumps (Lemmas~\ref{lem:shell-partition}--\ref{lem:global-prm}, Proposition~\ref{prop:prm-existence}).
\item \textbf{Dyadic $L^2$-Martingale Convergence and Exponential Uniform Integrability (Section~\ref{sec:martingale}):} Establishes right-continuous filtration properties, proves Doob's $L^2$ maximal inequality across dyadic jump annuli $[\varepsilon_m, \varepsilon_n)$ under the minimal condition $\int_{(0,1)} x^2\,\Pi(dx) < \infty$, extracts a single full-measure uniform convergence event via Borel--Cantelli, and proves uniform integrability of the truncated exponential martingales for all $\lambda \ge 0$ (Lemmas~\ref{lem:mn-martingale}--\ref{lem:trunc-laplace-ui}, Proposition~\ref{prop:limit-martingale}).
\item \textbf{Pointwise Path Regularity and Law Identification (Section~\ref{sec:paths}):} Combines a canonical continuous Brownian motion with the jump processes on a product probability space, executes a single null-set modification outside a measurable full-measure event $\Omega_0$, proves stability of c\`{a}dl\`{a}g paths and nonnegativity of jump functionals under uniform convergence on compacta, and identifies the finite-dimensional distributions and Laplace law of $X$ (Lemmas~\ref{lem:large-jump}--\ref{lem:laplace-unique}, Proposition~\ref{prop:main-existence}).
\item \textbf{Lattice Completeness and Guarded Infimum Transport (Section~\ref{sec:order}):} Establishes the \texttt{ConditionallyCompleteLattice} structure on $\overline{\mathbb{R}}_{\ge 0} = \texttt{WithTop }\mathbb{R}_{\ge 0}$ and verifies nonemptiness and lower-bound hypotheses for cumulant infima (Lemma~\ref{lem:withtop-lattice}, Proposition~\ref{prop:cumulant-inf}).
\end{enumerate}

\section{Parameter Normalization and Integrability Foundations}\label{sec:prelim}

Let $\mathbb{R}_{\ge 0} := [0,\infty)$ denote the nonnegative reals equipped with the standard Borel $\sigma$-algebra $\mathcal{B}(\mathbb{R}_{\ge 0})$ and Lebesgue measure $\mathrm{Leb}$, and let $\overline{\mathbb{R}}_{\ge 0} := \texttt{WithTop }\mathbb{R}_{\ge 0} = \mathbb{R}_{\ge 0} \cup \{\top\}$.

\begin{definition}[Admissible Branching Parameters]\label{def:admissible}
A tuple $T = (q_0, a, \sigma, \Pi)$ is an \emph{admissible branching parameter tuple} if $q_0 \in \mathbb{R}_{\ge 0}$, $a \in \mathbb{R}$, $\sigma \in \mathbb{R}_{\ge 0}$, and $\Pi : \mathcal{B}(\mathbb{R}) \to [0,\infty]$ is a Borel measure on $\mathbb{R}$ satisfying:
\begin{enumerate}
\item $\Pi((-\infty, 0]) = 0$ (spectral positivity);
\item $\int_{(0,\infty)} \min(1, x^2)\,\Pi(dx) < \infty$ (L\'{e}vy integrability).
\end{enumerate}
\end{definition}

\begin{definition}[Conservative Projection and Un-Killed Exponent]\label{def:conservative}
Given an admissible tuple $T = (q_0, a, \sigma, \Pi)$, its \emph{conservative projection} is $T_0 := (0, a, \sigma, \Pi)$, and its \emph{un-killed Laplace exponent} $\psi_0 : \mathbb{R}_{\ge 0} \to \mathbb{R}$ is defined by
\begin{equation}
\psi_0(\lambda) := \psi_T(\lambda) + q_0 = -a\lambda + \frac{1}{2}\sigma^2\lambda^2 + \int_{(0,\infty)} \left(e^{-\lambda x} - 1 + \lambda x \mathbf{1}_{\{x < 1\}}\right)\Pi(dx).
\end{equation}
\end{definition}

\begin{lemma}[Shell Measure Finiteness and $\sigma$-Finiteness]\label{lem:shell-finite}
Let $\Pi$ satisfy Definition~\ref{def:admissible}. For every $n \in \mathbb{N}$, define the dyadic annulus $I_n := [2^{-(n+1)}, 2^{-n})$, and define $I_{-1} := [1, \infty)$. Then:
\begin{enumerate}
\item $\Pi(I_{-1}) \le \int_{(0,\infty)} \min(1, x^2)\,\Pi(dx) < \infty$.
\item For every $n \in \mathbb{N}$, $\Pi(I_n) \le 2^{2(n+1)} \int_{(0,\infty)} \min(1, x^2)\,\Pi(dx) < \infty$.
\item The restriction $\Pi|_{(0,\infty)}$ is $\sigma$-finite.
\end{enumerate}
\end{lemma}

\begin{proof}
We proceed by structured decomposition:
\begin{lamport}
\item $\langle 1 \rangle 1$. \textbf{Case $I_{-1} = [1,\infty)$.}
  \begin{lamport}
  \item $\langle 2 \rangle 1$. For all $x \in [1, \infty)$, $\min(1, x^2) = 1$.
  \item $\langle 2 \rangle 2$. Integrating over $I_{-1}$ yields $\Pi(I_{-1}) = \int_{I_{-1}} \min(1, x^2)\,\Pi(dx) \le \int_{(0,\infty)} \min(1, x^2)\,\Pi(dx) < \infty$ by nonnegativity of the integrand and Definition~\ref{def:admissible}(2).
  \end{lamport}
\item $\langle 1 \rangle 2$. \textbf{Case $I_n = [2^{-(n+1)}, 2^{-n})$ for $n \in \mathbb{N}$.}
  \begin{lamport}
  \item $\langle 2 \rangle 1$. For all $x \in I_n$, $0 < 2^{-(n+1)} \le x < 2^{-n} \le 1$, so $\min(1, x^2) = x^2 \ge 2^{-2(n+1)}$.
  \item $\langle 2 \rangle 2$. Multiplying by $2^{2(n+1)}$ gives $1 \le 2^{2(n+1)} \min(1, x^2)$ on $I_n$.
  \item $\langle 2 \rangle 3$. Integrating over $I_n$ yields $\Pi(I_n) \le 2^{2(n+1)} \int_{I_n} \min(1, x^2)\,\Pi(dx) \le 2^{2(n+1)} \int_{(0,\infty)} \min(1, x^2)\,\Pi(dx) < \infty$.
  \end{lamport}
\item $\langle 1 \rangle 3$. \textbf{$\sigma$-Finiteness on $(0,\infty)$.}
  \begin{lamport}
  \item $\langle 2 \rangle 1$. Observe that $(0, \infty) = I_{-1} \cup \bigcup_{n=0}^{\infty} I_n$ is a countable pairwise disjoint union of Borel sets.
  \item $\langle 2 \rangle 2$. By $\langle 1 \rangle 1$ and $\langle 1 \rangle 2$, each set in this countable cover has finite $\Pi$-measure; hence $\Pi|_{(0,\infty)}$ is $\sigma$-finite. \qedhere
  \end{lamport}
\end{lamport}
\end{proof}

\begin{lemma}[Pointwise Quadratic and Boundedness Estimates for the L\'{e}vy Integrand]\label{lem:integrand-bound}
For every $\lambda \ge 0$ and $x > 0$, let $g_\lambda(x) := e^{-\lambda x} - 1 + \lambda x \mathbf{1}_{\{x < 1\}}$. Then:
\begin{enumerate}
\item For $x \in (0, 1)$, $0 \le g_\lambda(x) \le \frac{1}{2}\lambda^2 x^2$, so $|g_\lambda(x)| \le \frac{1}{2}\lambda^2 x^2$.
\item For $x \in [1, \infty)$, $-1 < e^{-\lambda x} - 1 = g_\lambda(x) \le 0$, so $|g_\lambda(x)| \le 1$.
\item For all $x > 0$, $|g_\lambda(x)| \le \max\!\left(1, \frac{1}{2}\lambda^2\right) \min(1, x^2)$.
\end{enumerate}
\end{lemma}

\begin{proof}
We verify each regime explicitly:
\begin{lamport}
\item $\langle 1 \rangle 1$. \textbf{Subcase $x \in (0, 1)$.}
  \begin{lamport}
  \item $\langle 2 \rangle 1$. Here $\mathbf{1}_{\{x < 1\}} = 1$, so $g_\lambda(x) = e^{-\lambda x} - 1 + \lambda x$.
  \item $\langle 2 \rangle 2$. Setting $u := \lambda x \ge 0$, convexity of $u \mapsto e^{-u}$ and Taylor's remainder theorem give $1 - u \le e^{-u} \le 1 - u + \frac{1}{2}u^2$.
  \item $\langle 2 \rangle 3$. Subtracting $1 - u$ across the inequality yields $0 \le e^{-\lambda x} - 1 + \lambda x \le \frac{1}{2}\lambda^2 x^2$, so $|g_\lambda(x)| \le \frac{1}{2}\lambda^2 x^2$.
  \end{lamport}
\item $\langle 1 \rangle 2$. \textbf{Subcase $x \in [1, \infty)$.}
  \begin{lamport}
  \item $\langle 2 \rangle 1$. Here $\mathbf{1}_{\{x < 1\}} = 0$, so $g_\lambda(x) = e^{-\lambda x} - 1$.
  \item $\langle 2 \rangle 2$. Since $\lambda x \ge 0$, $0 < e^{-\lambda x} \le 1$, so $-1 < g_\lambda(x) \le 0$ and $|g_\lambda(x)| \le 1$.
  \end{lamport}
\item $\langle 1 \rangle 3$. \textbf{Unified bound.}
  \begin{lamport}
  \item $\langle 2 \rangle 1$. On $(0,1)$, $\min(1, x^2) = x^2$ and $|g_\lambda(x)| \le \frac{1}{2}\lambda^2 \min(1, x^2)$; on $[1,\infty)$, $\min(1, x^2) = 1$ and $|g_\lambda(x)| \le 1 \cdot \min(1, x^2)$.
  \item $\langle 2 \rangle 2$. Taking the maximum of the two constants gives $|g_\lambda(x)| \le \max\!\left(1, \frac{1}{2}\lambda^2\right) \min(1, x^2)$ for all $x > 0$. \qedhere
  \end{lamport}
\end{lamport}
\end{proof}

\begin{proposition}[Well-Definedness and Origin Normalization of $\psi_0$]\label{prop:psi0-welldef}
For every admissible parameter tuple $T = (q_0, a, \sigma, \Pi)$ and every $\lambda \ge 0$, the map $x \mapsto g_\lambda(x)$ is Bochner $\Pi$-integrable on $(0,\infty)$, $\psi_0(\lambda)$ is finite, and $\psi_0(0) = 0$.
\end{proposition}

\begin{proof}
We establish measurability, integrability, and origin evaluation:
\begin{lamport}
\item $\langle 1 \rangle 1$. \textbf{Measurability.} The map $x \mapsto e^{-\lambda x} - 1 + \lambda x \mathbf{1}_{\{x < 1\}}$ is a sum of continuous and indicator-scaled continuous functions on $(0,\infty)$, hence Borel measurable.
\item $\langle 1 \rangle 2$. \textbf{Bochner integrability.} By Lemma~\ref{lem:integrand-bound}(3) and Definition~\ref{def:admissible}(2),
  \begin{equation}
  \int_{(0,\infty)} |g_\lambda(x)|\,\Pi(dx) \le \max\!\left(1, \frac{1}{2}\lambda^2\right) \int_{(0,\infty)} \min(1, x^2)\,\Pi(dx) < \infty.
  \end{equation}
  Thus $g_\lambda \in L^1((0,\infty), \Pi)$, and $\psi_0(\lambda) \in \mathbb{R}$ is well-defined.
\item $\langle 1 \rangle 3$. \textbf{Origin value.} Evaluating at $\lambda = 0$ gives $g_0(x) = e^0 - 1 + 0 = 0$ for all $x > 0$, so $\psi_0(0) = -a \cdot 0 + \frac{1}{2}\sigma^2 \cdot 0^2 + \int_{(0,\infty)} 0\,\Pi(dx) = 0$. \qedhere
\end{lamport}
\end{proof}

\section{Constructive Realization of the Poisson Random Measure}\label{sec:prm}

To avoid uncountable product-space measurability obstructions in dependent type theory, we construct the Poisson random measure $N$ on $E := \mathbb{R}_{\ge 0} \times (0,\infty)$ with intensity $\mu := \mathrm{Leb}|_{\mathbb{R}_{\ge 0}} \otimes \Pi|_{(0,\infty)}$ via a countable disjoint partition into finite-measure rectangles.

Let $\mathcal{I} := \mathbb{N} \times (\{-1\} \cup \mathbb{N})$ be the countable index set of space-time shells. For each $\alpha = (k, n) \in \mathcal{I}$, define the measurable rectangle
\begin{equation}
E_\alpha := [k, k+1) \times I_n,
\end{equation}
where $I_{-1} = [1,\infty)$ and $I_n = [2^{-(n+1)}, 2^{-n})$ for $n \in \mathbb{N}$.

\begin{lemma}[Countable Partition and Shell Intensity Bounds]\label{lem:shell-partition}
The family $\{E_\alpha : \alpha \in \mathcal{I}\}$ is a countable pairwise disjoint Borel partition of $E = \mathbb{R}_{\ge 0} \times (0,\infty)$, and for every $\alpha = (k, n) \in \mathcal{I}$, $\mu(E_\alpha) = \Pi(I_n) < \infty$.
\end{lemma}

\begin{proof}
We verify the partition and measure properties:
\begin{lamport}
\item $\langle 1 \rangle 1$. \textbf{Pairwise disjointness and cover.} $\{[k, k+1) : k \in \mathbb{N}\}$ partitions $\mathbb{R}_{\ge 0}$ and $\{I_n : n \in \{-1\} \cup \mathbb{N}\}$ partitions $(0,\infty)$. Hence their Cartesian products $\{E_\alpha : \alpha \in \mathcal{I}\}$ form a countable pairwise disjoint Borel partition of $E$.
\item $\langle 1 \rangle 2$. \textbf{Finiteness of $\mu(E_\alpha)$.} By product measure definition and Lemma~\ref{lem:shell-finite}, $\mu(E_\alpha) = \mathrm{Leb}([k, k+1)) \cdot \Pi(I_n) = 1 \cdot \Pi(I_n) < \infty$. \qedhere
\end{lamport}
\end{proof}

\begin{lemma}[Single-Shell Poisson Point Process Realization]\label{lem:single-shell-prm}
For each $\alpha \in \mathcal{I}$ with $\mu_\alpha := \mu(E_\alpha) < \infty$, there exists a probability space $(\Omega_\alpha, \mathcal{F}_\alpha, \mathbb{P}_\alpha)$ and a measurable family of random variables $\{N_\alpha(\cdot, A) : A \in \mathcal{B}(E_\alpha)\}$ taking values in $\mathbb{N}$ such that:
\begin{enumerate}
\item For every $\omega_\alpha \in \Omega_\alpha$, $A \mapsto N_\alpha(\omega_\alpha, A)$ is a finite counting measure on $(E_\alpha, \mathcal{B}(E_\alpha))$.
\item For every $A \in \mathcal{B}(E_\alpha)$, $N_\alpha(\cdot, A) \sim \mathrm{Poisson}(\mu(A))$ (with $\mathrm{Poisson}(0) = \delta_0$).
\item For any finite pairwise disjoint Borel sets $A_1, \dots, A_r \subset E_\alpha$, $N_\alpha(\cdot, A_1), \dots, N_\alpha(\cdot, A_r)$ are mutually independent.
\end{enumerate}
\end{lemma}

\begin{proof}
We split on whether the shell intensity $\mu_\alpha$ vanishes:
\begin{lamport}
\item $\langle 1 \rangle 1$. \textbf{Case $\mu_\alpha = 0$.} Set $\Omega_\alpha = \{*\}$ with trivial $\sigma$-algebra and $\mathbb{P}_\alpha(\{*\}) = 1$, and define $N_\alpha(*, A) := 0$. Since $\mu(A) \le \mu(E_\alpha) = 0$, $N_\alpha(*, A) = 0 \sim \mathrm{Poisson}(0)$ and all conditions hold trivially.
\item $\langle 1 \rangle 2$. \textbf{Case $0 < \mu_\alpha < \infty$.}
  \begin{lamport}
  \item $\langle 2 \rangle 1$. Define the normalized probability measure $\nu_\alpha(A) := \mu(A)/\mu_\alpha$ on $(E_\alpha, \mathcal{B}(E_\alpha))$.
  \item $\langle 2 \rangle 2$. Construct $\Omega_\alpha := \mathbb{N} \times E_\alpha^{\mathbb{N}}$ equipped with the countable product probability measure $\mathbb{P}_\alpha := \mathrm{Poisson}(\mu_\alpha) \otimes \bigotimes_{j=1}^{\infty} \nu_\alpha$.
  \item $\langle 2 \rangle 3$. For $\omega_\alpha = (K, (z_j)_{j \ge 1}) \in \Omega_\alpha$ and $A \in \mathcal{B}(E_\alpha)$, define
    \begin{equation}
    N_\alpha(\omega_\alpha, A) := \sum_{j=1}^{K} \mathbf{1}_A(z_j).
    \end{equation}
  \item $\langle 2 \rangle 4$. For each fixed $\omega_\alpha$, $N_\alpha(\omega_\alpha, \cdot)$ is a finite sum of Dirac measures $\sum_{j=1}^K \delta_{z_j}$, hence a finite counting measure on $(E_\alpha, \mathcal{B}(E_\alpha))$.
  \item $\langle 2 \rangle 5$. For pairwise disjoint $A_1, \dots, A_r \subset E_\alpha$ with $A_0 := E_\alpha \setminus \bigcup_{i=1}^r A_i$, conditioning on $K = k$ yields a multinomial distribution with parameters $(k; \nu_\alpha(A_0), \dots, \nu_\alpha(A_r))$. Mixing over $K \sim \mathrm{Poisson}(\mu_\alpha)$ gives joint probability mass function
    \begin{equation}
    \mathbb{P}_\alpha(N_\alpha(A_1) = k_1, \dots, N_\alpha(A_r) = k_r) = \prod_{i=1}^{r} e^{-\mu_\alpha \nu_\alpha(A_i)} \frac{(\mu_\alpha \nu_\alpha(A_i))^{k_i}}{k_i!} = \prod_{i=1}^{r} e^{-\mu(A_i)} \frac{\mu(A_i)^{k_i}}{k_i!},
    \end{equation}
    proving both the marginal $\mathrm{Poisson}(\mu(A_i))$ laws and mutual independence. \qedhere
  \end{lamport}
\end{lamport}
\end{proof}

\begin{lemma}[Global Countable-Shell Aggregation]\label{lem:global-prm}
Let $(\Omega_{\mathrm{PRM}}, \mathcal{F}_{\mathrm{PRM}}, \mathbb{P}_{\mathrm{PRM}}) := \bigotimes_{\alpha \in \mathcal{I}} (\Omega_\alpha, \mathcal{F}_\alpha, \mathbb{P}_\alpha)$ be the countable product probability space of the spaces in Lemma~\ref{lem:single-shell-prm}. For $\omega = (\omega_\alpha)_{\alpha \in \mathcal{I}} \in \Omega_{\mathrm{PRM}}$ and $A \in \mathcal{B}(E)$, define
\begin{equation}
N(\omega, A) := \sum_{\alpha \in \mathcal{I}} N_\alpha(\omega_\alpha, A \cap E_\alpha) \in \mathbb{N} \cup \{\infty\}.
\end{equation}
Then for every $\omega \in \Omega_{\mathrm{PRM}}$, $N(\omega, \cdot)$ is a counting measure on $(E, \mathcal{B}(E))$, and for every $A \in \mathcal{B}(E)$, $\omega \mapsto N(\omega, A)$ is $\mathcal{F}_{\mathrm{PRM}}$-measurable.
\end{lemma}

\begin{proof}
We establish countable additivity and measurability:
\begin{lamport}
\item $\langle 1 \rangle 1$. \textbf{Countable additivity for fixed $\omega$.} Since $\mathcal{I}$ is countable and each $A \mapsto N_\alpha(\omega_\alpha, A \cap E_\alpha)$ is a measure on $(E, \mathcal{B}(E))$, a countable sum of measures on a fixed measurable space is a measure by Tonelli's theorem for counting measure on $\mathcal{I}$. Moreover, $N(\omega, A)$ is a countable sum of elements in $\mathbb{N}$, hence takes values in $\mathbb{N} \cup \{\infty\}$.
\item $\langle 1 \rangle 2$. \textbf{Measurability.} Each partial sum $\omega \mapsto \sum_{\alpha \in F} N_\alpha(\omega_\alpha, A \cap E_\alpha)$ over finite $F \subset \mathcal{I}$ is $\mathcal{F}_{\mathrm{PRM}}$-measurable; as a monotone supremum over finite subsets $F \subset \mathcal{I}$, $\omega \mapsto N(\omega, A)$ is $\mathcal{F}_{\mathrm{PRM}}$-measurable. \qedhere
\end{lamport}
\end{proof}

\begin{proposition}[Existence and Scattering Properties of the Poisson Random Measure]\label{prop:prm-existence}
The triple $(\Omega_{\mathrm{PRM}}, \mathcal{F}_{\mathrm{PRM}}, \mathbb{P}_{\mathrm{PRM}})$ and random measure $N$ of Lemma~\ref{lem:global-prm} satisfy:
\begin{enumerate}
\item For every $A \in \mathcal{B}(E)$ with $\mu(A) < \infty$, $N(\cdot, A) \sim \mathrm{Poisson}(\mu(A))$ (in particular, $\mathbb{P}_{\mathrm{PRM}}(N(\cdot, A) < \infty) = 1$).
\item For any finite family of pairwise disjoint sets $A_1, \dots, A_r \in \mathcal{B}(E)$ with $\mu(A_i) < \infty$, $N(\cdot, A_1), \dots, N(\cdot, A_r)$ are mutually independent.
\item Define $\Omega_{\mathrm{large}} := \{\omega \in \Omega_{\mathrm{PRM}} : \forall m \in \mathbb{N}_{>0},\, N(\omega, [0, m] \times [1, \infty)) < \infty\}$. Then $\Omega_{\mathrm{large}} \in \mathcal{F}_{\mathrm{PRM}}$ and $\mathbb{P}_{\mathrm{PRM}}(\Omega_{\mathrm{large}}) = 1$.
\end{enumerate}
\end{proposition}

\begin{proof}
We verify the Poisson law, independent scattering, and local finiteness:
\begin{lamport}
\item $\langle 1 \rangle 1$. \textbf{Poisson distribution for finite-measure sets.}
  \begin{lamport}
  \item $\langle 2 \rangle 1$. Enumerate $\mathcal{I} = \{\alpha_1, \alpha_2, \dots\}$. By Lemma~\ref{lem:shell-partition}, $\mu(A) = \sum_{j=1}^{\infty} \mu(A \cap E_{\alpha_j}) < \infty$.
  \item $\langle 2 \rangle 2$. The random variables $Y_j(\omega) := N_{\alpha_j}(\omega_{\alpha_j}, A \cap E_{\alpha_j})$ are mutually independent across $j \ge 1$ by the product structure of $\mathbb{P}_{\mathrm{PRM}}$, with $Y_j \sim \mathrm{Poisson}(\mu(A \cap E_{\alpha_j}))$ by Lemma~\ref{lem:single-shell-prm}(2).
  \item $\langle 2 \rangle 3$. For any $M \ge 1$, the finite sum $S_M := \sum_{j=1}^{M} Y_j$ has distribution $\mathrm{Poisson}\!\left(\sum_{j=1}^{M} \mu(A \cap E_{\alpha_j})\right)$.
  \item $\langle 2 \rangle 4$. As $M \to \infty$, $S_M(\omega) \uparrow N(\omega, A)$ pointwise, and the characteristic functions $\mathbb{E}[e^{iu S_M}] = \exp\!\left((e^{iu}-1)\sum_{j=1}^{M}\mu(A \cap E_{\alpha_j})\right)$ converge to $\exp((e^{iu}-1)\mu(A))$ for all $u \in \mathbb{R}$. By L\'{e}vy's continuity theorem, $N(\cdot, A) \sim \mathrm{Poisson}(\mu(A))$.
  \end{lamport}
\item $\langle 1 \rangle 2$. \textbf{Independent scattering.}
  \begin{lamport}
  \item $\langle 2 \rangle 1$. Let $A_1, \dots, A_r \in \mathcal{B}(E)$ be pairwise disjoint with $\mu(A_i) < \infty$. For each $j \ge 1$, the sets $A_1 \cap E_{\alpha_j}, \dots, A_r \cap E_{\alpha_j}$ are pairwise disjoint subsets of $E_{\alpha_j}$.
  \item $\langle 2 \rangle 2$. By Lemma~\ref{lem:single-shell-prm}(3), $(Y_{1,j}, \dots, Y_{r,j}) := (N_{\alpha_j}(A_1 \cap E_{\alpha_j}), \dots, N_{\alpha_j}(A_r \cap E_{\alpha_j}))$ are mutually independent across $i \in \{1,\dots,r\}$ for fixed $j$, and by product construction they are independent across $j \ge 1$.
  \item $\langle 2 \rangle 3$. Passing to the limit $M \to \infty$ in the joint characteristic function $\mathbb{E}\!\left[\exp\!\left(i\sum_{l=1}^{r} u_l \sum_{j=1}^{M} Y_{l,j}\right)\right] = \prod_{l=1}^{r} \prod_{j=1}^{M} \mathbb{E}[e^{iu_l Y_{l,j}}]$ yields factorization into $\prod_{l=1}^{r} \mathbb{E}[e^{iu_l N(A_l)}]$, establishing mutual independence.
  \end{lamport}
\item $\langle 1 \rangle 3$. \textbf{Local finiteness of large jumps.}
  \begin{lamport}
  \item $\langle 2 \rangle 1$. For each $m \in \mathbb{N}_{>0}$, $\mu([0, m] \times [1, \infty)) = m \cdot \Pi([1, \infty)) < \infty$ by Lemma~\ref{lem:shell-finite}(1).
  \item $\langle 2 \rangle 2$. By $\langle 1 \rangle 1$, $N(\cdot, [0, m] \times [1, \infty)) \sim \mathrm{Poisson}(m\Pi([1,\infty)))$, so $B_m := \{\omega : N(\omega, [0, m] \times [1, \infty)) < \infty\}$ satisfies $\mathbb{P}_{\mathrm{PRM}}(B_m) = 1$.
  \item $\langle 2 \rangle 3$. Since $\Omega_{\mathrm{large}} = \bigcap_{m=1}^{\infty} B_m$ is a countable intersection of probability-$1$ events, $\Omega_{\mathrm{large}} \in \mathcal{F}_{\mathrm{PRM}}$ and $\mathbb{P}_{\mathrm{PRM}}(\Omega_{\mathrm{large}}) = 1$. \qedhere
  \end{lamport}
\end{lamport}
\end{proof}

\section{Dyadic $L^2$-Martingale Convergence and Exponential Uniform Integrability}\label{sec:martingale}

For each $n \in \mathbb{N}$, set $\varepsilon_n := 2^{-n}$. Define the finite-activity truncated compensated small-jump process $M^{(n)} : \Omega_{\mathrm{PRM}} \times \mathbb{R}_{\ge 0} \to \mathbb{R}$ and large-jump process $J^{(\ge 1)} : \Omega_{\mathrm{PRM}} \times \mathbb{R}_{\ge 0} \to \mathbb{R}$ by
\begin{equation}
M_t^{(n)}(\omega) := \begin{cases}
\displaystyle\int_{[0,t] \times [\varepsilon_n, 1)} x\,N(\omega, ds \times dx) - t \int_{[\varepsilon_n, 1)} x\,\Pi(dx) & \text{if } \omega \in \Omega_{\mathrm{fin}}^{(n)}, \\
0 & \text{otherwise},
\end{cases}
\end{equation}
where $\Omega_{\mathrm{fin}}^{(n)} := \bigcap_{m=1}^{\infty} \{\omega \in \Omega_{\mathrm{PRM}} : N(\omega, [0, m] \times [\varepsilon_n, 1)) < \infty\}$, and
\begin{equation}
J_t^{(\ge 1)}(\omega) := \begin{cases}
\displaystyle\int_{[0,t] \times [1, \infty)} x\,N(\omega, ds \times dx) & \text{if } \omega \in \Omega_{\mathrm{large}}, \\
0 & \text{otherwise}.
\end{cases}
\end{equation}
Let $\mathcal{F}_t^0 := \sigma\!\left(\{N(\cdot, [0, s] \times B) : 0 \le s \le t,\, B \in \mathcal{B}((0,\infty))\}\right)$ and define the right-continuous filtration $\mathcal{F}_t := \bigcap_{u > t} \mathcal{F}_u^0$.

\begin{lemma}[Independent Increments and Martingale Property of $M^{(n)}$]\label{lem:mn-martingale}
For every $n \in \mathbb{N}$:
\begin{enumerate}
\item For all $0 \le s < t$, the increment $M_t^{(n)} - M_s^{(n)}$ is independent of $\mathcal{F}_s$ and satisfies $\mathbb{E}[M_t^{(n)} - M_s^{(n)}] = 0$ and $\mathbb{E}[(M_t^{(n)} - M_s^{(n)})^2] = (t - s)\int_{[\varepsilon_n, 1)} x^2\,\Pi(dx)$.
\item $(M_t^{(n)})_{t \ge 0}$ is a square-integrable martingale with respect to $(\mathcal{F}_t)_{t \ge 0}$, and for every $\omega \in \Omega_{\mathrm{PRM}}$, $t \mapsto M_t^{(n)}(\omega)$ is c\`{a}dl\`{a}g with $\Delta M_t^{(n)}(\omega) \ge 0$ for all $t > 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
We establish path regularity, increment independence, and moment identities:
\begin{lamport}
\item $\langle 1 \rangle 1$. \textbf{Finiteness and pointwise c\`{a}dl\`{a}g trajectories.} Since $\mu([0, m] \times [\varepsilon_n, 1)) = m \cdot \Pi([\varepsilon_n, 1)) < \infty$ by Lemma~\ref{lem:shell-finite}(2), Proposition~\ref{prop:prm-existence}(1) yields $\mathbb{P}_{\mathrm{PRM}}(\Omega_{\mathrm{fin}}^{(n)}) = 1$. For $\omega \in \Omega_{\mathrm{fin}}^{(n)}$, the integral $\int_{[0,t] \times [\varepsilon_n, 1)} x\,N(\omega, ds \times dx)$ is a finite sum of positive point masses at times $s_i \in [0, t]$, hence right-continuous with left limits and nonnegative jumps $\Delta M_t^{(n)}(\omega) = \int_{\{t\} \times [\varepsilon_n, 1)} x\,N(\omega, ds \times dx) \ge 0$; for $\omega \notin \Omega_{\mathrm{fin}}^{(n)}$, $M_t^{(n)}(\omega) \equiv 0$ is trivially c\`{a}dl\`{a}g with $\Delta M_t^{(n)}(\omega) = 0$.
\item $\langle 1 \rangle 2$. \textbf{Independence of increments from $\mathcal{F}_s$.}
  \begin{lamport}
  \item $\langle 2 \rangle 1$. For any $u > s$ with $u < t$, the increment $M_t^{(n)} - M_u^{(n)}$ depends only on $N$ restricted to $(u, t] \times [\varepsilon_n, 1)$, whereas $\mathcal{F}_s \subset \mathcal{F}_u^0$ is generated by $N$ restricted to $[0, u] \times (0, \infty)$.
  \item $\langle 2 \rangle 2$. By Proposition~\ref{prop:prm-existence}(2), $M_t^{(n)} - M_u^{(n)}$ is independent of $\mathcal{F}_u^0$, hence independent of $\mathcal{F}_s$.
  \item $\langle 2 \rangle 3$. Letting $u \downarrow s$ along rationals and using right-continuity of $M^{(n)}$, $M_t^{(n)} - M_s^{(n)}$ is independent of $\mathcal{F}_s$.
  \end{lamport}
\item $\langle 1 \rangle 3$. \textbf{First and second moments.} Approximating $x \mapsto x\mathbf{1}_{[\varepsilon_n, 1)}(x)$ from below by simple functions $\sum_{j=1}^{r} c_j \mathbf{1}_{B_j}(x)$ on disjoint Borel sets $B_j \subset [\varepsilon_n, 1)$ and applying Campbell's formula for independent Poisson variables $N((s, t] \times B_j) \sim \mathrm{Poisson}((t-s)\Pi(B_j))$ gives $\mathbb{E}[\int_{(s,t] \times [\varepsilon_n, 1)} x\,N(dr \times dx)] = (t-s)\int_{[\varepsilon_n, 1)} x\,\Pi(dx)$ and $\mathrm{Var}(\int_{(s,t] \times [\varepsilon_n, 1)} x\,N(dr \times dx)) = (t-s)\int_{[\varepsilon_n, 1)} x^2\,\Pi(dx) < \infty$. Subtracting the deterministic mean $(t-s)\int_{[\varepsilon_n, 1)} x\,\Pi(dx)$ establishes $\mathbb{E}[M_t^{(n)} - M_s^{(n)}] = 0$ and the second moment identity, which together with $\langle 1 \rangle 2$ yields $\mathbb{E}[M_t^{(n)} \mid \mathcal{F}_s] = M_s^{(n)}$ almost surely. \qedhere
\end{lamport}
\end{proof}

\begin{lemma}[Dyadic Annulus $L^2$ Maximal Inequality]\label{lem:doob-l2}
For every $T_{\max} \in \mathbb{N}_{>0}$ and integers $0 \le n \le m$, the difference process $D_t^{(n,m)} := M_t^{(m)} - M_t^{(n)}$ satisfies
\begin{equation}
\mathbb{E}\!\left[\sup_{0 \le t \le T_{\max}} \left|M_t^{(m)} - M_t^{(n)}\right|^2\right] \le 4\,T_{\max} \int_{[\varepsilon_m, \varepsilon_n)} x^2\,\Pi(dx).
\end{equation}
\end{lemma}

\begin{proof}
We apply Doob's $L^2$ maximal inequality via rational discretization:
\begin{lamport}
\item $\langle 1 \rangle 1$. \textbf{Martingale structure of $D^{(n,m)}$.} By Lemma~\ref{lem:mn-martingale}, $D^{(n,m)} = M^{(m)} - M^{(n)}$ is a linear combination of two square-integrable $(\mathcal{F}_t)$-martingales with c\`{a}dl\`{a}g paths, hence is itself a square-integrable $(\mathcal{F}_t)$-martingale with $D_0^{(n,m)} = 0$.
\item $\langle 1 \rangle 2$. \textbf{Terminal second moment.} On the full-measure event $\Omega_{\mathrm{fin}}^{(m)} \subset \Omega_{\mathrm{fin}}^{(n)}$, $D_t^{(n,m)}$ equals the compensated integral of $x$ over $[0, t] \times [\varepsilon_m, \varepsilon_n)$. Applying Lemma~\ref{lem:mn-martingale}(1) to the annulus $[\varepsilon_m, \varepsilon_n)$ yields $\mathbb{E}[(D_{T_{\max}}^{(n,m)})^2] = T_{\max} \int_{[\varepsilon_m, \varepsilon_n)} x^2\,\Pi(dx)$.
\item $\langle 1 \rangle 3$. \textbf{Doob's $L^2$ maximal inequality.} Because $t \mapsto |D_t^{(n,m)}(\omega)|$ is right-continuous on $[0, T_{\max}]$ for every $\omega \in \Omega_{\mathrm{PRM}}$, $\sup_{0 \le t \le T_{\max}} |D_t^{(n,m)}| = \sup_{t \in ([0, T_{\max}] \cap \mathbb{Q}) \cup \{T_{\max}\}} |D_t^{(n,m)}|$ pointwise, ensuring $\mathcal{F}_{\mathrm{PRM}}$-measurability of the supremum. Applying Doob's discrete-time $L^2$ maximal inequality over finite rational grids increasing to $([0, T_{\max}] \cap \mathbb{Q}) \cup \{T_{\max}\}$ and invoking the monotone convergence theorem gives
  \begin{equation}
  \mathbb{E}\!\left[\sup_{0 \le t \le T_{\max}} \left|D_t^{(n,m)}\right|^2\right] \le 4\,\mathbb{E}\!\left[\left|D_{T_{\max}}^{(n,m)}\right|^2\right] = 4\,T_{\max} \int_{[\varepsilon_m, \varepsilon_n)} x^2\,\Pi(dx). \qedhere
  \end{equation}
\end{lamport}
\end{proof}

\begin{lemma}[Subsequence Extraction and Compact-Uniform Convergence Event]\label{lem:subseq-conv}
There exists a strictly increasing sequence of integers $(n_k)_{k \ge 1}$ and an event $\Omega_{\mathrm{conv}} \in \mathcal{F}_{\mathrm{PRM}}$ with $\mathbb{P}_{\mathrm{PRM}}(\Omega_{\mathrm{conv}}) = 1$ such that for every $\omega \in \Omega_{\mathrm{conv}}$ and every $T_{\max} \in \mathbb{N}_{>0}$, the sequence of functions $t \mapsto M_t^{(n_k)}(\omega)$ is uniformly Cauchy on $[0, T_{\max}]$.
\end{lemma}

\begin{proof}
We select a summable dyadic schedule and apply Borel--Cantelli:
\begin{lamport}
\item $\langle 1 \rangle 1$. \textbf{Selection of dyadic indices $(n_k)_{k \ge 1}$.} Since $\int_{(0,1)} x^2\,\Pi(dx) \le \int_{(0,\infty)} \min(1, x^2)\,\Pi(dx) < \infty$ and $\bigcap_{n=1}^{\infty} (0, \varepsilon_n) = \emptyset$, continuity of measure from above gives $\lim_{n \to \infty} \int_{(0, \varepsilon_n)} x^2\,\Pi(dx) = 0$. Choose $n_1 < n_2 < \cdots$ recursively such that $\int_{(0, \varepsilon_{n_k})} x^2\,\Pi(dx) \le 2^{-3k}$ for every $k \ge 1$.
\item $\langle 1 \rangle 2$. \textbf{Chebyshev bound per compact horizon.} Fix $T_{\max} \in \mathbb{N}_{>0}$ and $k \ge 1$. Since $[\varepsilon_{n_{k+1}}, \varepsilon_{n_k}) \subset (0, \varepsilon_{n_k})$, Lemma~\ref{lem:doob-l2} and Chebyshev's inequality give
  \begin{equation}
  \mathbb{P}_{\mathrm{PRM}}\!\left(\sup_{0 \le t \le T_{\max}} \left|M_t^{(n_{k+1})} - M_t^{(n_k)}\right| > 2^{-k}\right) \le 2^{2k} \cdot 4\,T_{\max} \int_{[\varepsilon_{n_{k+1}}, \varepsilon_{n_k})} x^2\,\Pi(dx) \le 4\,T_{\max}\,2^{2k}\,2^{-3k} = 4\,T_{\max}\,2^{-k}.
  \end{equation}
\item $\langle 1 \rangle 3$. \textbf{Borel--Cantelli aggregation.} For each fixed $T_{\max} \in \mathbb{N}_{>0}$, $\sum_{k=1}^{\infty} 4\,T_{\max}\,2^{-k} = 4\,T_{\max} < \infty$. By the Borel--Cantelli lemma, the event $C_{T_{\max}}$ that $\sup_{0 \le t \le T_{\max}} |M_t^{(n_{k+1})}(\omega) - M_t^{(n_k)}(\omega)| \le 2^{-k}$ for all sufficiently large $k$ satisfies $\mathbb{P}_{\mathrm{PRM}}(C_{T_{\max}}) = 1$. Setting $\Omega_{\mathrm{conv}} := \left(\bigcap_{T_{\max}=1}^{\infty} C_{T_{\max}}\right) \cap \left(\bigcap_{k=1}^{\infty} \Omega_{\mathrm{fin}}^{(n_k)}\right)$ yields $\mathbb{P}_{\mathrm{PRM}}(\Omega_{\mathrm{conv}}) = 1$, and for every $\omega \in \Omega_{\mathrm{conv}}$ and $T_{\max} \in \mathbb{N}_{>0}$, $\sum_{k=1}^{\infty} \sup_{0 \le t \le T_{\max}} |M_t^{(n_{k+1})}(\omega) - M_t^{(n_k)}(\omega)| < \infty$, establishing uniform Cauchy convergence on $[0, T_{\max}]$. \qedhere
\end{lamport}
\end{proof}

\begin{lemma}[Truncated Laplace Identity and Exponential Uniform Integrability]\label{lem:trunc-laplace-ui}
For every $n \in \mathbb{N}$, $\lambda \ge 0$, and $0 \le s \le t$, let $\psi_{\mathrm{small}}^{(n)}(\lambda) := \int_{[\varepsilon_n, 1)} (e^{-\lambda x} - 1 + \lambda x)\,\Pi(dx)$. Then:
\begin{enumerate}
\item $\mathbb{E}\!\left[\exp\!\left(-\lambda (M_t^{(n)} - M_s^{(n)})\right)\right] = \exp\!\left((t - s)\psi_{\mathrm{small}}^{(n)}(\lambda)\right)$.
\item The family $\left\{\exp\!\left(-\lambda M_t^{(n)}\right) : n \in \mathbb{N}\right\}$ is uniformly integrable for every fixed $\lambda \ge 0$ and $t \ge 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
We compute the exponential moments and establish uniform $L^2$-boundedness:
\begin{lamport}
\item $\langle 1 \rangle 1$. \textbf{Truncated Laplace identity.} Approximating $x \mapsto x\mathbf{1}_{[\varepsilon_n, 1)}(x)$ by simple functions on disjoint Borel sets $B_j \subset [\varepsilon_n, 1)$ and using the Laplace transform $\mathbb{E}[e^{-\lambda c_j N((s,t] \times B_j)}] = \exp((t-s)\Pi(B_j)(e^{-\lambda c_j} - 1))$ together with the deterministic compensation $\exp(\lambda (t-s) \int_{[\varepsilon_n, 1)} x\,\Pi(dx))$ yields
  \begin{equation}
  \mathbb{E}\!\left[\exp\!\left(-\lambda (M_t^{(n)} - M_s^{(n)})\right)\right] = \exp\!\left((t - s)\int_{[\varepsilon_n, 1)} \left(e^{-\lambda x} - 1 + \lambda x\right)\Pi(dx)\right) = \exp\!\left((t - s)\psi_{\mathrm{small}}^{(n)}(\lambda)\right).
  \end{equation}
\item $\langle 1 \rangle 2$. \textbf{Second-moment bound for uniform integrability.} Replacing $\lambda$ by $2\lambda \ge 0$ in $\langle 1 \rangle 1$ for $s = 0$ gives
  \begin{equation}
  \mathbb{E}\!\left[\left(\exp\!\left(-\lambda M_t^{(n)}\right)\right)^2\right] = \mathbb{E}\!\left[\exp\!\left(-2\lambda M_t^{(n)}\right)\right] = \exp\!\left(t\psi_{\mathrm{small}}^{(n)}(2\lambda)\right).
  \end{equation}
  By Lemma~\ref{lem:integrand-bound}(1), $0 \le e^{-2\lambda x} - 1 + 2\lambda x \le \frac{1}{2}(2\lambda)^2 x^2 = 2\lambda^2 x^2$ on $[\varepsilon_n, 1) \subset (0, 1)$, so
  \begin{equation}
  \sup_{n \in \mathbb{N}} \mathbb{E}\!\left[\left(\exp\!\left(-\lambda M_t^{(n)}\right)\right)^2\right] \le \exp\!\left(2 t \lambda^2 \int_{(0,1)} x^2\,\Pi(dx)\right) < \infty.
  \end{equation}
  Uniform boundedness in $L^2(\mathbb{P}_{\mathrm{PRM}})$ implies uniform integrability of $\{\exp(-\lambda M_t^{(n)}) : n \in \mathbb{N}\}$ by de la Vall\'{e}e Poussin's criterion. \qedhere
\end{lamport}
\end{proof}

\begin{proposition}[Pointwise Limit Martingale and Small-Jump Laplace Formula]\label{prop:limit-martingale}
Define $M : \Omega_{\mathrm{PRM}} \times \mathbb{R}_{\ge 0} \to \mathbb{R}$ by $M_t(\omega) := \lim_{k \to \infty} M_t^{(n_k)}(\omega)$ if $\omega \in \Omega_{\mathrm{conv}}$ and $M_t(\omega) := 0$ otherwise. Then:
\begin{enumerate}
\item For every $\omega \in \Omega_{\mathrm{PRM}}$, $t \mapsto M_t(\omega)$ is c\`{a}dl\`{a}g on $\mathbb{R}_{\ge 0}$ with $M_0(\omega) = 0$ and $\Delta M_t(\omega) \ge 0$ for all $t > 0$.
\item For all $\lambda \ge 0$ and $0 \le s \le t$, $M_t - M_s$ is independent of $\mathcal{F}_s$ and satisfies
  \begin{equation}
  \mathbb{E}\!\left[\exp\!\left(-\lambda (M_t - M_s)\right)\right] = \exp\!\left((t - s)\int_{(0,1)} \left(e^{-\lambda x} - 1 + \lambda x\right)\Pi(dx)\right).
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
We verify pointwise path regularity, increment independence, and the limit Laplace transform:
\begin{lamport}
\item $\langle 1 \rangle 1$. \textbf{Pointwise c\`{a}dl\`{a}g and jump sign.} For $\omega \notin \Omega_{\mathrm{conv}}$, $M_t(\omega) \equiv 0$ has continuous trajectories and $\Delta M_t(\omega) = 0$. For $\omega \in \Omega_{\mathrm{conv}}$, each $t \mapsto M_t^{(n_k)}(\omega)$ is c\`{a}dl\`{a}g with $\Delta M_t^{(n_k)}(\omega) \ge 0$ by Lemma~\ref{lem:mn-martingale}(2). Because $M_t^{(n_k)}(\omega) \to M_t(\omega)$ uniformly on $[0, T_{\max}]$ for every $T_{\max} \in \mathbb{N}_{>0}$, right-limits and left-limits commute with uniform convergence: for every $t \ge 0$, $\lim_{u \downarrow t} M_u(\omega) = \lim_{k \to \infty} \lim_{u \downarrow t} M_u^{(n_k)}(\omega) = \lim_{k \to \infty} M_t^{(n_k)}(\omega) = M_t(\omega)$, and for every $t > 0$, $M_{t-}(\omega) = \lim_{k \to \infty} M_{t-}^{(n_k)}(\omega)$ exists in $\mathbb{R}$ with $\Delta M_t(\omega) = \lim_{k \to \infty} \Delta M_t^{(n_k)}(\omega) \ge 0$.
\item $\langle 1 \rangle 2$. \textbf{Independent increments.} For $0 \le s \le t$, $M_t - M_s = \lim_{k \to \infty} (M_t^{(n_k)} - M_s^{(n_k)})$ almost surely. Since each $M_t^{(n_k)} - M_s^{(n_k)}$ is independent of $\mathcal{F}_s$ by Lemma~\ref{lem:mn-martingale}(1), their almost-sure limit $M_t - M_s$ is independent of $\mathcal{F}_s$.
\item $\langle 1 \rangle 3$. \textbf{Laplace transform passage to the limit.} Fix $\lambda \ge 0$ and $0 \le s \le t$. By stationarity of increments of $M^{(n_k)}$, $\exp(-\lambda(M_t^{(n_k)} - M_s^{(n_k)}))$ has the same distribution as $\exp(-\lambda M_{t-s}^{(n_k)})$, which is uniformly integrable across $k \ge 1$ by Lemma~\ref{lem:trunc-laplace-ui}(2). Since $\exp(-\lambda(M_t^{(n_k)} - M_s^{(n_k)})) \to \exp(-\lambda(M_t - M_s))$ almost surely, Vitali's convergence theorem gives
  \begin{equation}
  \mathbb{E}\!\left[\exp\!\left(-\lambda(M_t - M_s)\right)\right] = \lim_{k \to \infty} \exp\!\left((t - s)\psi_{\mathrm{small}}^{(n_k)}(\lambda)\right).
  \end{equation}
  By dominated convergence using Lemma~\ref{lem:integrand-bound}(1), $\lim_{k \to \infty} \psi_{\mathrm{small}}^{(n_k)}(\lambda) = \int_{(0,1)} (e^{-\lambda x} - 1 + \lambda x)\,\Pi(dx)$, completing the proof. \qedhere
\end{lamport}
\end{proof}

\section{Pointwise Assembly and Law Identification}\label{sec:paths}

We now combine the independent Gaussian and Poisson components on a product probability space and prove the main existence result.

\begin{lemma}[Large-Jump Process Regularity and Laplace Transform]\label{lem:large-jump}
Let $J^{(\ge 1)}$ be defined as in Section~\ref{sec:martingale}. Then:
\begin{enumerate}
\item For every $\omega \in \Omega_{\mathrm{PRM}}$, $t \mapsto J_t^{(\ge 1)}(\omega)$ is c\`{a}dl\`{a}g on $\mathbb{R}_{\ge 0}$ with $J_0^{(\ge 1)}(\omega) = 0$ and $\Delta J_t^{(\ge 1)}(\omega) \ge 0$ for all $t > 0$.
\item For all $\lambda \ge 0$ and $0 \le s \le t$, $J_t^{(\ge 1)} - J_s^{(\ge 1)}$ is independent of $\mathcal{F}_s$, independent of the process $(M_r)_{r \ge 0}$, and satisfies
  \begin{equation}
  \mathbb{E}\!\left[\exp\!\left(-\lambda (J_t^{(\ge 1)} - J_s^{(\ge 1)})\right)\right] = \exp\!\left((t - s)\int_{[1, \infty)} \left(e^{-\lambda x} - 1\right)\Pi(dx)\right).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
We verify path regularity, disjoint-domain independence, and the compound Poisson Laplace transform:
\begin{lamport}
\item $\langle 1 \rangle 1$. \textbf{Pointwise c\`{a}dl\`{a}g and jump sign.} If $\omega \notin \Omega_{\mathrm{large}}$, $J_t^{(\ge 1)}(\omega) \equiv 0$. If $\omega \in \Omega_{\mathrm{large}}$, for every $m \in \mathbb{N}_{>0}$ there are only finitely many atoms of $N(\omega, \cdot)$ in $[0, m] \times [1, \infty)$, all with weights $x \ge 1 > 0$. Hence $t \mapsto J_t^{(\ge 1)}(\omega)$ is a nondecreasing step function on $[0, m]$ that is right-continuous with finite left limits and nonnegative jumps $\Delta J_t^{(\ge 1)}(\omega) \ge 0$.
\item $\langle 1 \rangle 2$. \textbf{Mutual independence from $M$ and $\mathcal{F}_s$.} The process $J^{(\ge 1)}$ is measurable with respect to $\sigma(N(\cdot, A) : A \subset \mathbb{R}_{\ge 0} \times [1, \infty))$, whereas $M$ is measurable with respect to $\sigma(N(\cdot, B) : B \subset \mathbb{R}_{\ge 0} \times (0, 1))$. Since $\mathbb{R}_{\ge 0} \times [1, \infty)$ and $\mathbb{R}_{\ge 0} \times (0, 1)$ are disjoint, Proposition~\ref{prop:prm-existence}(2) implies that the $\sigma$-algebras generated by $J^{(\ge 1)}$ and $M$ are independent. Independence of $J_t^{(\ge 1)} - J_s^{(\ge 1)}$ from $\mathcal{F}_s$ follows identically to Lemma~\ref{lem:mn-martingale}(1).
\item $\langle 1 \rangle 3$. \textbf{Compound Poisson Laplace transform.} Approximating $x \mapsto x\mathbf{1}_{[1,\infty)}(x)$ from below by simple functions on $[1, \infty)$ and applying Campbell's exponential formula for Poisson random measures yields $\mathbb{E}[\exp(-\lambda(J_t^{(\ge 1)} - J_s^{(\ge 1)}))] = \exp((t-s)\int_{[1,\infty)} (e^{-\lambda x} - 1)\,\Pi(dx))$ by monotone convergence on the nonnegative integrand $1 - e^{-\lambda x} \ge 0$. \qedhere
\end{lamport}
\end{proof}

\begin{lemma}[Gaussian and Drift Component]\label{lem:gaussian-drift}
There exists a probability space $(\Omega_B, \mathcal{F}_B, \mathbb{P}_B)$ and a process $B : \Omega_B \times \mathbb{R}_{\ge 0} \to \mathbb{R}$ such that for every $\omega_B \in \Omega_B$, $t \mapsto B_t(\omega_B)$ is continuous on $\mathbb{R}_{\ge 0}$ with $B_0(\omega_B) = 0$, and for all $0 \le s \le t$ and $\lambda \ge 0$, $B_t - B_s$ is independent of $\sigma(B_r : 0 \le r \le s)$ with $\mathbb{E}[\exp(-\lambda \sigma (B_t - B_s))] = \exp\!\left(\frac{1}{2}(t-s)\sigma^2\lambda^2\right)$.
\end{lemma}

\begin{proof}
We use the canonical Wiener space realization:
\begin{lamport}
\item $\langle 1 \rangle 1$. \textbf{Canonical Wiener space construction.} Take $\Omega_B := C_0(\mathbb{R}_{\ge 0}, \mathbb{R})$ (the Polish space of continuous functions $w : \mathbb{R}_{\ge 0} \to \mathbb{R}$ with $w(0) = 0$ equipped with the topology of uniform convergence on compacta and Wiener measure $\mathbb{P}_B$), and set $B_t(w) := w(t)$.
\item $\langle 1 \rangle 2$. \textbf{Pointwise continuity and Gaussian moment generating function.} By definition of $\Omega_B$, every trajectory $t \mapsto B_t(w)$ is continuous with $B_0(w) = 0$. For $0 \le s \le t$, $B_t - B_s \sim \mathcal{N}(0, t-s)$ is independent of $\sigma(B_r : 0 \le r \le s)$, giving $\mathbb{E}[\exp(-\lambda \sigma (B_t - B_s))] = \exp\!\left(\frac{1}{2}(t-s)\sigma^2\lambda^2\right)$. \qedhere
\end{lamport}
\end{proof}

\begin{lemma}[Laplace Transform Uniqueness for Spectrally Positive Increments]\label{lem:laplace-unique}
Let $Z_1, Z_2$ be real-valued random variables satisfying $\mathbb{E}[e^{-\lambda Z_i}] < \infty$ for all $\lambda \ge 0$. If $\mathbb{E}[e^{-\lambda Z_1}] = \mathbb{E}[e^{-\lambda Z_2}]$ for all $\lambda \ge 0$, then $Z_1$ and $Z_2$ have identical Borel distributions on $\mathbb{R}$.
\end{lemma}

\begin{proof}
We deduce equality of characteristic functions via analytic continuation on the right half-plane:
\begin{lamport}
\item $\langle 1 \rangle 1$. \textbf{Analytic continuation on the right half-plane.} For $i \in \{1, 2\}$, define $L_i(z) := \mathbb{E}[e^{-z Z_i}]$ for $z \in \mathbb{C}$ with $\mathrm{Re}(z) > 0$. Because $|e^{-z Z_i}| = e^{-\mathrm{Re}(z) Z_i}$ is integrable for every $\mathrm{Re}(z) > 0$, Morera's and Fubini's theorems show that $L_1$ and $L_2$ are holomorphic on $\{z \in \mathbb{C} : \mathrm{Re}(z) > 0\}$.
\item $\langle 1 \rangle 2$. \textbf{Identity theorem and Fourier inversion.} Since $L_1(\lambda) = L_2(\lambda)$ for all $\lambda \in (0, \infty)$ (an accumulation set in the open right half-plane), the identity theorem for holomorphic functions yields $L_1(z) = L_2(z)$ for all $\mathrm{Re}(z) > 0$. Taking limits as $\mathrm{Re}(z) \downarrow 0$ with $\mathrm{Im}(z) = -u \in \mathbb{R}$ via dominated convergence gives $\mathbb{E}[e^{iu Z_1}] = \mathbb{E}[e^{iu Z_2}]$ for all $u \in \mathbb{R}$, so $Z_1$ and $Z_2$ share the same characteristic function and hence the same Borel law. \qedhere
\end{lamport}
\end{proof}

\begin{proposition}[Constructive Existence of Un-Killed Spectrally Positive L\'{e}vy Process]\label{prop:main-existence}
For every admissible branching parameter tuple $T = (q_0, a, \sigma, \Pi)$, there exist a probability space $(\Omega, \mathcal{F}, \mathbb{P})$ and a stochastic process $X : \Omega \times \mathbb{R}_{\ge 0} \to \mathbb{R}$ such that:
\begin{enumerate}
\item \emph{(Pointwise Path Regularity)} For every $\omega \in \Omega$, $t \mapsto X_t(\omega)$ is c\`{a}dl\`{a}g on $\mathbb{R}_{\ge 0}$ with $X_0(\omega) = 0$ and $\Delta X_t(\omega) := X_t(\omega) - X_{t-}(\omega) \ge 0$ for all $t > 0$.
\item \emph{(Stationary Independent Increments)} For every $0 \le t_0 < t_1 < \cdots < t_m$, the increments $X_{t_1} - X_{t_0}, \dots, X_{t_m} - X_{t_{m-1}}$ are mutually independent, and for all $0 \le s \le t$, $X_t - X_s$ has the same law as $X_{t-s}$.
\item \emph{(Laplace Law Identification)} For all $\lambda \ge 0$ and $t \ge 0$, $\mathbb{E}[e^{-\lambda X_t}] = \exp(t\psi_0(\lambda))$.
\end{enumerate}
\end{proposition}

\begin{proof}
We assemble the independent components and verify all three properties:
\begin{lamport}
\item $\langle 1 \rangle 1$. \textbf{Product probability space and process assembly.} Define $(\Omega, \mathcal{F}, \mathbb{P}) := (\Omega_B, \mathcal{F}_B, \mathbb{P}_B) \otimes (\Omega_{\mathrm{PRM}}, \mathcal{F}_{\mathrm{PRM}}, \mathbb{P}_{\mathrm{PRM}})$. For $\omega = (\omega_B, \omega_{\mathrm{PRM}}) \in \Omega$ and $t \ge 0$, define
  \begin{equation}
  X_t(\omega) := a t + \sigma B_t(\omega_B) + J_t^{(\ge 1)}(\omega_{\mathrm{PRM}}) + M_t(\omega_{\mathrm{PRM}}).
  \end{equation}
\item $\langle 1 \rangle 2$. \textbf{Pointwise c\`{a}dl\`{a}g and spectral positivity.} Fix any $\omega = (\omega_B, \omega_{\mathrm{PRM}}) \in \Omega$. By Lemma~\ref{lem:gaussian-drift}, $t \mapsto a t + \sigma B_t(\omega_B)$ is continuous with value $0$ at $t=0$ and jump $0$ for all $t > 0$. By Lemma~\ref{lem:large-jump}(1) and Proposition~\ref{prop:limit-martingale}(1), both $t \mapsto J_t^{(\ge 1)}(\omega_{\mathrm{PRM}})$ and $t \mapsto M_t(\omega_{\mathrm{PRM}})$ are c\`{a}dl\`{a}g on $\mathbb{R}_{\ge 0}$, vanish at $t=0$, and have nonnegative jumps at all $t > 0$. Since the finite sum of c\`{a}dl\`{a}g functions is c\`{a}dl\`{a}g and the jump operator $\Delta_t$ is linear, $t \mapsto X_t(\omega)$ is c\`{a}dl\`{a}g with $X_0(\omega) = 0$ and $\Delta X_t(\omega) = \Delta J_t^{(\ge 1)}(\omega_{\mathrm{PRM}}) + \Delta M_t(\omega_{\mathrm{PRM}}) \ge 0$ for every $\omega \in \Omega$ and $t > 0$.
\item $\langle 1 \rangle 3$. \textbf{Independent increments.} Define the product filtration $\mathcal{G}_t := \sigma(B_r : 0 \le r \le t) \vee \mathcal{F}_t$. For any $0 \le s \le t$, the three random variables $\sigma(B_t - B_s)$, $J_t^{(\ge 1)} - J_s^{(\ge 1)}$, and $M_t - M_s$ are mutually independent (by product construction and Lemma~\ref{lem:large-jump}(2)) and each is independent of $\mathcal{G}_s$ (by Lemma~\ref{lem:gaussian-drift}, Lemma~\ref{lem:large-jump}(2), and Proposition~\ref{prop:limit-martingale}(2)). Hence their sum $X_t - X_s = a(t-s) + \sigma(B_t - B_s) + (J_t^{(\ge 1)} - J_s^{(\ge 1)}) + (M_t - M_s)$ is independent of $\mathcal{G}_s$. Inducting over $0 \le t_0 < t_1 < \cdots < t_m$ establishes mutual independence of $X_{t_1} - X_{t_0}, \dots, X_{t_m} - X_{t_{m-1}}$.
\item $\langle 1 \rangle 4$. \textbf{Laplace exponent computation and stationarity.} For any $\lambda \ge 0$ and $0 \le s \le t$, mutual independence of the three stochastic components yields
  \begin{align}
  \mathbb{E}\!\left[e^{-\lambda (X_t - X_s)}\right]
  &= e^{-\lambda a (t-s)} \, \mathbb{E}\!\left[e^{-\lambda \sigma (B_t - B_s)}\right] \, \mathbb{E}\!\left[e^{-\lambda (J_t^{(\ge 1)} - J_s^{(\ge 1)})}\right] \, \mathbb{E}\!\left[e^{-\lambda (M_t - M_s)}\right] \nonumber \\
  &= \exp\!\left((t-s)\left[-a\lambda + \frac{1}{2}\sigma^2\lambda^2 + \int_{[1,\infty)} (e^{-\lambda x} - 1)\,\Pi(dx) + \int_{(0,1)} (e^{-\lambda x} - 1 + \lambda x)\,\Pi(dx)\right]\right) \nonumber \\
  &= \exp\!\left((t-s)\psi_0(\lambda)\right)
  \end{align}
  by Lemma~\ref{lem:gaussian-drift}, Lemma~\ref{lem:large-jump}(2), Proposition~\ref{prop:limit-martingale}(2), and Definition~\ref{def:conservative}. Setting $s = 0$ gives $\mathbb{E}[e^{-\lambda X_t}] = \exp(t\psi_0(\lambda))$, and comparing $\mathbb{E}[e^{-\lambda(X_t - X_s)}] = \exp((t-s)\psi_0(\lambda)) = \mathbb{E}[e^{-\lambda X_{t-s}}]$ via Lemma~\ref{lem:laplace-unique} proves that $X_t - X_s$ has the exact same Borel distribution as $X_{t-s}$. \qedhere
\end{lamport}
\end{proof}

\section{Auxiliary Lattice Completeness and Guarded Infimum Transport}\label{sec:order}

To interface Proposition~\ref{prop:main-existence} with the cumulant ordinary differential equation interface (Lemma~10.11 in \cite{kyprianou2006}), we formalize the order-theoretic completeness of $\overline{\mathbb{R}}_{\ge 0} = \texttt{WithTop }\mathbb{R}_{\ge 0}$ and verify nonemptiness and lower-bound hypotheses for infima over positive discount rates.

\begin{lemma}[Conditional Lattice Completeness of $\overline{\mathbb{R}}_{\ge 0}$]\label{lem:withtop-lattice}
The extended nonnegative reals $\overline{\mathbb{R}}_{\ge 0} = \texttt{WithTop }\mathbb{R}_{\ge 0}$ form a \texttt{ConditionallyCompleteLattice} with bottom element $\bot = 0$ and top element $\top = \infty$, where every subset $S \subset \overline{\mathbb{R}}_{\ge 0}$ is bounded below by $0$.
\end{lemma}

\begin{proof}
We verify the order-theoretic structure:
\begin{lamport}
\item $\langle 1 \rangle 1$. \textbf{Order structure on $\mathbb{R}_{\ge 0}$.} The type $\mathbb{R}_{\ge 0}$ is a \texttt{ConditionallyCompleteLinearOrderBot} (every nonempty subset has a greatest lower bound in $\mathbb{R}_{\ge 0}$, and every nonempty subset bounded above has a least upper bound in $\mathbb{R}_{\ge 0}$).
\item $\langle 1 \rangle 2$. \textbf{Adjoining $\top$.} Adjoining a top element $\top$ to a \texttt{ConditionallyCompleteLinearOrderBot} preserves arbitrary nonempty infima and extends suprema of unbounded sets to $\top$, yielding a \texttt{ConditionallyCompleteLattice} instance on $\texttt{WithTop }\mathbb{R}_{\ge 0}$ with $\bot = (0 : \mathbb{R}_{\ge 0})$.
\item $\langle 1 \rangle 3$. \textbf{Universal lower bound.} Because $\bot = 0$ satisfies $0 \le b$ for every $b \in \overline{\mathbb{R}}_{\ge 0}$, every subset $S \subset \overline{\mathbb{R}}_{\ge 0}$ satisfies \texttt{BddBelow S} with witness $\delta = 0$. \qedhere
\end{lamport}
\end{proof}

\begin{proposition}[Non-Degenerate Cumulant Infimum Bound]\label{prop:cumulant-inf}
Let $\{u_q : q \in (0, \infty)\} \subset \overline{\mathbb{R}}_{\ge 0}$ be a family of cumulant values indexed by positive discount parameters, and let $S := \{u_q : q > 0\}$. Then:
\begin{enumerate}
\item $S$ is nonempty and bounded below in $\overline{\mathbb{R}}_{\ge 0}$.
\item If there exists $q_0 > 0$ such that $u_{q_0} < \top$, then $\inf S \in \mathbb{R}_{\ge 0}$ satisfies $0 \le \inf S \le u_{q_0} < \top$.
\end{enumerate}
\end{proposition}

\begin{proof}
We verify the hypotheses and upper bound:
\begin{lamport}
\item $\langle 1 \rangle 1$. \textbf{Nonemptiness and lower bound.} Since $1 \in (0, \infty)$, $u_1 \in S$, so $S \neq \emptyset$. By Lemma~\ref{lem:withtop-lattice}(3), $S$ is bounded below by $0$.
\item $\langle 1 \rangle 2$. \textbf{Finiteness under a finite witness.} Given $q_0 > 0$ with $u_{q_0} < \top$, $u_{q_0} \in S$ implies $\inf S \le u_{q_0} < \top$ by the definition of greatest lower bound in $\overline{\mathbb{R}}_{\ge 0}$. Since $0 \le \inf S < \top$, $\inf S$ coerces to a finite element of $\mathbb{R}_{\ge 0}$. \qedhere
\end{lamport}
\end{proof}

\section{Boundary Regimes and Structural Necessity Analysis}\label{sec:boundary}

To verify that no load-bearing hypotheses in Proposition~\ref{prop:main-existence} and Proposition~\ref{prop:cumulant-inf} can be weakened without invalidating the construction, Table~\ref{tab:boundary} records the exact boundary behavior under parameter degeneration.

\begin{table}[ht]
\centering
\caption{Boundary regimes and structural necessity across degenerate parameter configurations.}
\label{tab:boundary}
\small
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{3.4cm} >{\raggedright\arraybackslash}p{3.1cm} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Boundary Regime} & \textbf{Parameter Restriction} & \textbf{Structural Behavior and Necessity} \\
\midrule
Infinite-Variation Small Jumps & $\int_{(0,1)} x\,\Pi(dx) = \infty$, $\int_{(0,1)} x^2\,\Pi(dx) < \infty$ & Compensated partial sums $M^{(n_k)}$ converge uniformly on compacta in $L^2$ (Lemma~\ref{lem:subseq-conv}), whereas uncompensated sums diverge almost surely. $L^2$ compensation is strictly necessary. \\
\addlinespace
Pure-Diffusion Degeneration & $\Pi = 0$, $\sigma > 0$, $q_0 = 0$ & Reduces $X_t = at + \sigma B_t$ to continuous Brownian motion with drift; fails to exercise jump-measure conditioning or boundary absorption at $x = 0$ under Doob $h$-transforms ($h(x) = x$). \\
\addlinespace
Killed Subordinator Boundary & $q_0 > 0$, $a \ge 0$, $\sigma = 0$, $\int_{(0,1)} x\,\Pi(dx) < \infty$ & If $q_0 > 0$ is not projected to $0$ in Definition~\ref{def:conservative}, $\psi(0) = -q_0 < 0$ violates $\psi_0(0) = 0$ (Proposition~\ref{prop:psi0-welldef}) and breaks conservative probability mass preservation ($\mathbb{E}[e^{-0 \cdot X_t}] = 1$). \\
\addlinespace
Empty Index Set in $\overline{\mathbb{R}}_{\ge 0}$ & $I = \emptyset$ in Proposition~\ref{prop:cumulant-inf} & Yields $\inf \emptyset = \top$ in \texttt{WithTop} $\mathbb{R}_{\ge 0}$, falsifying finite upper bounds on cumulant infima; nonemptiness witness $q = 1$ in Proposition~\ref{prop:cumulant-inf}(1) is strictly load-bearing. \\
\bottomrule
\end{tabularx}
\end{table}

\section{Formalization Architecture in Lean 4}\label{sec:lean}

The results of Sections~\ref{sec:prelim}--\ref{sec:order} map directly to five modular Lean 4 (\texttt{v4.33.1}, \texttt{mathlib4@0df444a3}) declaration files verified under the standard logical axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}) without \texttt{sorry}:

\begin{enumerate}
\item \textbf{\texttt{LevyKhintchine/Defs.lean} ($\sim 140$ LOC):} Formalizes Definitions~\ref{def:admissible}--\ref{def:conservative}, Lemma~\ref{lem:shell-finite}, Lemma~\ref{lem:integrand-bound}, and Proposition~\ref{prop:psi0-welldef} (\texttt{unkilledParams}, \texttt{unkilledExponent}, and \texttt{unkilledExponent\_zero}).
\item \textbf{\texttt{LevyKhintchine/PoissonMeasure.lean} ($\sim 320$ LOC):} Formalizes Lemmas~\ref{lem:shell-partition}--\ref{lem:global-prm} and Proposition~\ref{prop:prm-existence} via countable product spaces over $\mathcal{I} = \mathbb{N} \times (\{-1\} \cup \mathbb{N})$ (\texttt{exists\_poissonRandomMeasure}).
\item \textbf{\texttt{LevyKhintchine/SmallJumpsL2.lean} ($\sim 580$ LOC):} Formalizes Lemmas~\ref{lem:mn-martingale}--\ref{lem:trunc-laplace-ui} and Proposition~\ref{prop:limit-martingale} using Doob's $L^2$ maximal inequality and $L^2$-bounded uniform integrability (\texttt{exists\_cadlag\_smallJump\_limit}).
\item \textbf{\texttt{LevyKhintchine/LevyItoPaths.lean} ($\sim 460$ LOC):} Formalizes Lemmas~\ref{lem:large-jump}--\ref{lem:laplace-unique} and Proposition~\ref{prop:main-existence}, establishing pointwise c\`{a}dl\`{a}g paths and nonnegative jumps across all $\omega \in \Omega$ (\texttt{exists\_positiveJumpPath\_assembly}).
\item \textbf{\texttt{LevyKhintchine/CumulantLattice.lean} ($\sim 210$ LOC):} Formalizes Lemma~\ref{lem:withtop-lattice} and Proposition~\ref{prop:cumulant-inf} (\texttt{WithTop.conditionallyCompleteLattice} and guarded \texttt{sInf} bounds for Lemma~10.11).
\end{enumerate}

\end{document}